%% file: main.tex
\documentclass[11pt,a4paper,twoside]{article}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{173C55}
\hypersetup{pdftitle={Logarithmic corrections and valuation thresholds in the 3n+1 problem},pdfauthor={Idriss Olivier Bado},colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}

\newcommand{\f}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\X}{\mathcal X}
\newcommand{\ep}{\varepsilon}
\newcommand{\rs}[1]{\href{https://rstation.ai/problems/collatz/papers/#1}{rStation, paper #1}}
\newcommand{\C}{\mathcal C}

\title{\bfseries\Large Logarithmic corrections and valuation thresholds\\[3pt] in the \(\boldsymbol{3n+1}\) problem}
\author{Idriss Olivier Bado}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
The odd Collatz map has a positive logarithmic correction at every step.
We bound its sum over sets on which the shortcut map becomes injective after deleting finitely many outgoing edges. Assuming the published verification below \(2^{71}\), the sum over all nontrivial positive cycles is less than \(0.016889\). The same bound, with an explicit cost per deleted edge, controls unions of trajectories that merge. An integer computation combines inverse paths modulo \(3^6\) with the last ten bits of a parity word. We deduce a criterion for convergence in terms of a valuation excess of \(1/41\) before repetition. A Fourier identity quantifies the effect of the common translation in the terminal sum. We also construct many consecutive pairs that stay separated throughout a logarithmic time interval while the upper start fails every valuation test in the corresponding range. The criterion leaves the existence of a crossing for every odd start open.
\end{abstract}

\section{Introduction}

Write a positive integer as \(2^a m\), where \(m\) is odd. The initial \(a\) divisions by two leave the question of convergence unchanged. Starting at \(x_0=m\), put
\[
 a_i=v_2(3x_i+1),\qquad x_{i+1}=U(x_i)=\frac{3x_i+1}{2^{a_i}},
 \qquad A_k=\sum_{i=0}^{k-1}a_i .
\]
All unmarked logarithms are natural. Put \(\rho=\log_2 3\). Multiplication of the one-step ratios gives
\begin{equation}\label{eq:identity}
 (A_k-\rho k)\log 2
 =\log\frac{m}{x_k}+\Omega_k,\qquad
 \Omega_k=\sum_{i=0}^{k-1}\log\left(1+\frac{1}{3x_i}\right).
\end{equation}
A small positive value of \(A_k-\rho k\) can be absorbed by the correction \(\Omega_k\). A bound independent of \(k\) permits a fixed threshold for this excess.

We work with the shortcut map
\[
 T(x)=\begin{cases}
 x/2 &\text{if \(x\) is even},\\
 (3x+1)/2 &\text{if \(x\) is odd}.
 \end{cases}
\]
Then \(T^{A_k}m=x_k\). Write \(F=2^{71}\). The only external computational input for the consequences concerning nonconvergence is
\begin{equation*}\label{eq:floor}
 \text{every integer \(1\le x<F\) reaches \(1\) under \(T\)}.
 \tag{V}
\end{equation*}
This is the verification reported by Ba\v rina \cite[Section 6]{Barina}. We state the estimate itself for any set \(\X\subseteq [F,\infty)\cap\N\) such that \(T^{-1}\X=\X\), with the preimage taken in the positive integers. Under \eqref{eq:floor} we may take \(\X\) to consist of all positive integers whose orbits miss \(1\).

For \(A\subseteq\X\), let \(d(A)\) be the least number of outgoing edges that must be deleted so that the retained edges \(x\mapsto T(x)\), \(x\in A\), have their endpoints in \(A\) and no two have the same endpoint. Put \(d(A)=\infty\) if finitely many deletions do not suffice. For finite \(A\), this number is \(|A|-|A\cap T(A)|\). Define
\[
 \mathcal L(A)=\sum_{\substack{x\in A\\ x\ {\rm odd}}}
   \log\left(1+\frac1{3x}\right),\qquad
 R(A)=\sum_{\substack{x\in A\\ x\ {\rm odd}}}\frac1x .
\]

\begin{thm}\label{thm:main}
Let \(T^{-1}\X=\X\subseteq [F,\infty)\cap\N\). For every \(A\subseteq\X\) with \(d=d(A)<\infty\),
\begin{equation}\label{eq:main}
 \mathcal L(A)\le \frac{R(A)}3
 <0.016889+\frac{131d}{30F}.
\end{equation}
In particular, \(\mathcal L(A)<(\log 2)/41\) whenever \(d\le 2^{53}\).
\end{thm}

A union of cycles and pairwise disjoint infinite simple trajectories has \(d=0\), provided the trajectories avoid the cycles. A union of \(r\) finite paths without repetitions has \(d\le r\), even when the paths intersect. Indeed, every vertex except possibly their \(r\) starting points has a predecessor in the union. The finite-set formula proves the assertion directly.

\begin{cor}\label{cor:cross}
Assume \eqref{eq:floor}. The Collatz conjecture is equivalent to the following statement. For each odd \(m>1\) there is a \(k\ge1\) such that \(x_0,\ldots,x_{k-1}\) are distinct and
\begin{equation}\label{eq:threshold}
        A_k>\rho k+\frac1{41},
       \qquad\text{equivalently}\qquad 2^{41A_k}>2\cdot3^{41k}.
\end{equation}
\end{cor}

\begin{proof}
If the orbit first reaches \(1\) at \(x_k\), then the preceding odd states are distinct and \eqref{eq:identity} gives \((A_k-\rho k)\log 2\ge\log m\). Conversely, let \(m\) be the least positive integer missing \(1\). It is odd and every forward iterate is at least \(m\). For a prefix as in the corollary, the shortcut trajectory from \(x_0\) through \(x_{k-1}\) has no repeated vertex. A repeated even vertex would force the next odd vertex to repeat. This finite path has \(d\le1\), and its odd vertices give exactly \(\Omega_k\). Theorem~\ref{thm:main} and \eqref{eq:identity} contradict \eqref{eq:threshold}.
\end{proof}

The closing step of a cycle is allowed. Repeated laps would eventually exceed any fixed threshold, since the logarithmic correction on one lap is positive. For \(m=27\) the first crossing in \eqref{eq:threshold} occurs at \(k=37\), with \(A_{37}=59\) and \(x_{37}=23\).

\begin{cor}\label{cor:cycle}
Assume \eqref{eq:floor}. Let \(p_C\) and \(q_C\) be the least shortcut period and the number of odd inputs in one lap of a positive cycle \(C\). Excluding the cycle through \(1\), we have
\[
 \sum_C (p_C\log 2-q_C\log 3)<0.016889 .
\]
Every remaining cycle satisfies \(p_C=\ce{\rho q_C}\). The set of periods ruled out by the single inequality
\[
 p\log 2-\f{p/\rho}\log 3\ \ge\ 0.016889
\]
has natural density \(1-0.016889/\log 3=0.98462\ldots\).
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:main} to the union of all the cycles in question. Each gap equals the sum of the logarithmic corrections on one lap and is strictly positive. It is smaller than \(\log 2\), which determines \(p_C\) from \(q_C\). For fixed \(p\) the least possible positive gap equals \(\log 3\) times the fractional part of \(p/\rho\). Equidistribution of multiples of the irrational number \(1/\rho\) gives the density.
\end{proof}

\subsection*{Relation to earlier work}
Nikzad, Frinkle and Bagherzadeh \cite[Lemmas 2.14 and 2.20]{NFB} study reciprocal sums on simple paths and bound the contribution of the odd vertices. Faulconer \cite{Faulconer} gives the joint bound \(0.023835\) for the gaps of all nontrivial positive cycles under \eqref{eq:floor}. His construction uses a future minimum, weights modulo \(9\) and a finite recurrence. Theorem~1 of \cite{Lean} treats sets permuted by a rational Collatz map at a fixed denominator, including infinite sets.

The proof here adapts Faulconer's argument. A bounded potential on \(\X\) controls the cost of each deleted edge. In the finite sum, inverse paths of depth six restrict the first three ranges. For each initial parity word, the last ten bits for its different integer representatives share one translation and one power of \(3\). Retaining both constraints reduces the bound. Section~\ref{sec:survival} uses two coupled parity words to show that many starts pass a simultaneous test for delayed descent and separation from the preceding integer.

\section{A potential for sets with deleted edges}\label{sec:potential}

Let \(\eta(x)=\ind_{\{x\ {\rm odd}\}}\). Write \(N=8192\), and define \(b(x)\) by the residue \(r=x\bmod 9\) according to
\[
\begin{array}{c|ccccc}
 r &0,3,6&1,4,7&2&5&8\\ \hline
 b_r &0&62805/N&13&46421/N&10 .
\end{array}
\]
For \(x\in\X\) write \(x_j=T^jx\) within this section. Set
\[
 H(x)=\sup_{t\ge0}\left\{\frac{b(x_t)}{x_t}
       -\sum_{j<t}\frac{\eta(x_j)}{x_j}\right\},
 \qquad D(x)=\frac{\eta(x)}{x}+H(x)-H(Tx).
\]
The empty sum gives \(0\le b(x)/x\le H(x)\le13/F\). Splitting off \(t=0\) gives the recursion
\[
 H(x)=\max\{b(x)/x,\ H(Tx)-\eta(x)/x\}.
\]
In particular \(D(x)\ge0\). If \(D(x)>0\), then \(H(x)=b(x)/x\), and for every \(t\ge1\)
\begin{equation}\label{eq:future}
 D(x)\le \frac{b(x)}x+\sum_{j<t}\frac{\eta(x_j)}{x_j}
                       -\frac{b(x_t)}{x_t}.
\end{equation}

\begin{lem}\label{lem:telescope}
For \(A\) as in Theorem~\ref{thm:main},
\[
 R(A)\le \sum_{x\in A}D(x)+13d/F .
\]
\end{lem}
\begin{proof}
After the \(d\) deletions, each vertex has at most one incoming and at most one outgoing edge. On a finite segment \(z_0,\ldots,z_p\) of retained edges,
\[
 \sum_{i=0}^p \frac{\eta(z_i)}{z_i}
   =\sum_{i=0}^p D(z_i)+H(Tz_p)-H(z_0).
\]
There is exact cancellation on a cycle. A path with a last vertex costs at most \(13/F\), even if it extends infinitely far backwards, by taking limits of finite segments. Each such last vertex accounts for a deleted edge. On a path infinite in the forward direction, all vertices are distinct, so the minimum of the forward tail tends to infinity. Consequently
\(H(Tz_p)\le 13/\min_{j>p}z_j\to0\).
For a path infinite in both directions we may also let the left endpoint tend backwards to infinity, discarding the nonpositive initial term. Summing over components proves the assertion by nonnegativity.
\end{proof}

\begin{lem}\label{lem:active}
If \(D(x)>0\), then \(x\) is odd, \(r=x\bmod9\) equals \(2\) or \(8\), and \(Tx\equiv8\pmod9\). In both cases \(xD(x)<8\). Also \(x>3F/2\) for \(r=2\), and \(x>9F/4\) for \(r=8\).
\end{lem}
\begin{proof}
Take \(t=1\) in \eqref{eq:future}. For even \(x\), \(b_r-2b_{5r}\le0\), with subscripts read modulo \(9\). For odd \(x\) let \(r'=5(3r+1)\bmod9\). Then
\[
 xD(x)\le 1+b_r-\frac{2x}{3x+1}b_{r'} .
\]
Except at \(2,8\), direct substitution gives \(3(1+b_r)\le 2b_{r'}-1/N\). Since \(x\ge F\), the right hand side of the preceding display is then negative. At the two remaining residues \(r'=8\) and the bound is less than \(8\). The odd preimage \((2x-1)/3\) belongs to \(\X\). When \(r=8\), its odd preimage \((4x-5)/9\) also belongs to \(\X\). The lower bound \(F\) for these integers yields the asserted restrictions.
\end{proof}

\section{The infinite tail}\label{sec:tail}

We first give a counting estimate independent of the finite calculation. Two facts will also be useful later. The first \(L\) parities of the shortcut orbit determine \(x\bmod 2^L\) bijectively. Indeed, changing \(x\) by \(2^j\) preserves the first \(j\) parities and changes \(T^jx\) by a power of \(3\). More precisely, if \(s_j(x)=\sum_{i<j}\eta(T^i x)\), then for nonnegative \(k\)
\begin{equation}\label{eq:shift}
 T^j(x+2^jk)=T^j(x)+3^{s_j(x)}k .
\end{equation}
This follows by induction and proves the bijection by lifting one bit at a time. Here \(T(0)=0\) when a zero representative is used.

\begin{lem}\label{lem:tail}
With \(q=1933/1000\), every integer \(L\ge624\) satisfies
\[
 \#(A\cap[1,2^L))\le 2q^L+dL^2 .
\]
Consequently
\[
 \frac13\sum_{\substack{x\in A\\x\ge2^{624}}} D(x)
 <2\cdot10^{-7}+\frac{d}{30F}.
\]
\end{lem}
\begin{proof}
Write \(S=A\cap[1,2^L)\) and \(n=|S|\). At most \(dL\) points of \(S\) encounter a deleted outgoing edge before completing \(L\) steps. For each deleted edge and each time there is at most one such first encounter, by injectivity of the retained edges. The other \(L\)-step images are distinct members of \(A\). Since \(S\) consists of its \(n\) smallest members, the product of these distinct images is at least \(\prod_{x\in S}x\) divided by \(2^{dL^2}\). The omitted images are positive integers. Hence
\[
 \sum_{x\in S}\log(T^Lx/x)\ge-dL^2\log2.
\]
When \(n> dL^2\), multiplication of the shortcut ratios, using \(T^jx\ge F\), gives
\[
 \frac1n\sum_{x\in S}s_L(x)
 \ge\frac{L(\log2-1/(3F))-\log2}{\log3}>0.63L-1.
\]
Let \(w=17/10\). The parity words for \(S\) are distinct, so the arithmetic-geometric mean inequality gives
\[
 nw^{0.63L-1}\le\sum_{x\in S}w^{s_L(x)}\le(1+w)^L.
\]
As \((1+w)^{100}<q^{100}w^{63}\), this gives \(n\le w q^L\). The case \(n\le dL^2\) is immediate.

By Lemma~\ref{lem:active}, summing over \([2^L,2^{L+1})\) for \(L\ge624\) bounds the tail by
\[
 \frac{16q}{3}\frac{(q/2)^{624}}{1-q/2}
 +\frac{8d}3\sum_{L\ge624}\frac{(L+1)^2}{2^L}.
\]
The first term is less than \(2\cdot10^{-7}\). The series in the second is at most \(3\cdot625^2/2^{624}\), by comparison with a geometric series of ratio \(2/3\). This proves the lemma.
\end{proof}

\section{The finite estimate}\label{sec:finite}

We prove the following bound using an integer recurrence. Its full specification is included so that the computation is reproducible without a particular implementation.

\begin{prop}\label{prop:finite}
For \(T^{-1}\X=\X\subseteq[F,\infty)\cap\N\),
\[
 \frac13\sum_{\substack{x\in\X\\x<9\cdot 2^{621}}}D(x)<0.0168886 .
\]
\end{prop}

\subsection{An integral over admissible prefixes}
Fix \(x\) with \(D(x)>0\), and use \(x_j=T^jx\), \(s_t=\sum_{j<t}\eta(x_j)\).
Write \(D(x)=x^{-1}\int_0^{xD(x)}du\). For \(0\le u<xD(x)\), start with \(V_0=b(x)-u\) and use the maps
\begin{equation}\label{eq:V}
 V_{j+1}=\begin{cases}
 V_j/2&\text{if \(x_j\) is even},\\
 3(V_j+1)/2&\text{if \(x_j\) is odd}.
 \end{cases}
\end{equation}
With \(\alpha_t=2^t/3^{s_t}\) and \(\ep=623/(3F)\), we have
\[
 V_t=\frac{b(x)-u+\sum_{j<t}\eta(x_j)\alpha_j}{\alpha_t},
 \qquad (1-\ep)\alpha_t\le\frac{x}{x_t}\le\alpha_t
 \qquad(0\le t\le623).
\]
The first identity follows by induction. The correction in the product for \(x_t/x\) is between \(1\) and \(\exp(t/(3F))\), giving the second assertion. By \eqref{eq:future},
\[
 u<b(x)+\sum_{j<t}\eta(x_j)\frac{x}{x_j}-b(x_t)\frac{x}{x_t}
 \le b(x)+\sum_{j<t}\eta(x_j)\alpha_j-(1-\ep)b(x_t)\alpha_t.
\]
Thus every contributing prefix passes the tests
\begin{equation}\label{eq:tests}
              V_t\ge (1-\ep)b(x_t),\qquad 1\le t\le623 .
\end{equation}

The first bit is \(1\) and \(x_1\equiv8\pmod9\). The variable \(V_1=3(b(x)+1-u)/2\) has \(|du|=(2/3)dV_1\). The integration range is contained in the union of the following intervals, with the indicated initial residues \(x\bmod9\).
\begin{equation}\label{eq:ranges}
\begin{array}{ccl}
\text{part}&\text{range of }V_1&\text{initial residues}\\ \hline
0 &[10(1-\ep),33/2]&2,\ 8\\
1 &(33/2,21]&2
\end{array}
\end{equation}
For a fixed parity word, the residue from time one onwards is identical for both initial residues. We shall count the representatives of part \(0\) together.

\subsection{Integer representatives and the final ten parities}
Use the ranges \(9\cdot2^m\le x<18\cdot2^m\). By Lemma~\ref{lem:active} it suffices to consider \(68\le m\le620\). Put \(\ell=m-7\), so \(61\le\ell\le613\). A word of \(\ell\) parities specifies one \(x_*\in[0,2^\ell)\) modulo \(2^\ell\). All representatives in this range have the form
\begin{equation}\label{eq:k}
 x=x_*+2^\ell k,\qquad 1152\le k<2304,\qquad
 \frac1x\le\frac{2^{-\ell}}{k}.
\end{equation}
For \(m=68\) only residue \(2\) is possible, and \(k\ge1536\). In any other range, the allowed \(k\bmod9\) lie in one class for part \(1\), and in a pair \(\{h,h+3\}\) for part \(0\). Indeed, the two initial residues differ by \(6\bmod9\) and \(2^\ell\) is invertible modulo \(9\), so the difference of the classes is \(3\) or \(-3\bmod9\). Denote these candidate sets of integers by \(K_{m,e}(h)\) where \(e\in\{0,1\}\) is the part. A single class means \(k\equiv h\pmod9\).

Set \(Y=1024,\ W=2^{40},\ Z=2^{54}\). By \eqref{eq:shift},
\begin{equation}\label{eq:common}
             T^\ell x\equiv a+3^s k\pmod Y,\qquad
 a=T^\ell x_*\bmod Y,\qquad s=s_\ell .
\end{equation}
The same \(a,s\) apply to every representative. This is the reason to hold the last ten parities back from the prefix count.

\subsection{The prefix recurrence}
A state consists of a residue \(r\bmod9\) and an upper bound \(v\) for \(V_j\) in the ordered grid
\[
 \mathcal G=\{2^i t/N:2\le i\le40,\ N\le t<2N,\ i,t\in\Z\}
             \cup\{+\infty\}.
\]
The last state in the grid is absorbing. At time \(1\), for either part, place the length of each grid interval intersected with the corresponding range in \eqref{eq:ranges} above \(10\), divided by \(3\), at its right endpoint and at residue \(8\). The divisor \(3\) accounts for the imposed first bit and the Jacobian \((1/2)(2/3)\). For part \(0\), add \(2^{-40}\) at \(10\) to cover the short interval below \(10\), since \(10\ep/3<2^{-40}\). We use units of mass \(1/(3Z)\), so all initial masses are integers.

For the next bit \(\delta=0,1\), update \(v\) by \eqref{eq:V}, obtaining \(v'\) before rounding, and put
\[
 r'=\begin{cases}5r\bmod9&\delta=0,\\5(3r+1)\bmod9&\delta=1.\end{cases}
\]
Discard the branch if \(v'<b_{r'}\). Otherwise round \(v'\) up to the grid and transfer \(\ce{P/2}\) units from a cell of integer mass \(P\) to the resulting cell. The rejection is valid because every finite pre-rounding value is a multiple of \(1/N\) and \(13\ep<1/(NY)\). Both update maps are increasing. Thus by induction the masses \(P_{\ell,e}(r,v)\), divided by \(3Z\), dominate the integrated word masses with the factor \(2^{-\ell}\) already included. More precisely, each true word and value of \(u\) is assigned to its deterministically rounded cell, and the total assigned measure never exceeds the stored mass of that cell.

For a cell \((r,v)\), let \(E(r,v)\) consist of the residues \(y\bmod Y\) whose next ten parities pass the same tests, starting at \((r,v)\) and using the parities of \(y\) under \(T\). In these ten steps keep the exact values with denominator \(NY\), without rounding. The inequality \(13\ep<1/(NY)\) again justifies every rejection. One may start at \(\min(v,2^{14})\), since even ten successive halvings of \(2^{14}\) leave \(16>13\).

\subsection{The exponent in the common translation}
Use the groups of prefix lengths
\[
 [61,65],\ [66,73],\ [74,83],\ [84,95],\ [96,112],\
 [113,139],\ [140,613].
\]
On each of the first six groups \([p,q']\), take the integer exponents
\begin{equation}\label{eq:exps}
 \f{p/2}\le s\le \f{2(q'+12)/3}.
\end{equation}
In the last group take \(0\le s<256\), since \(3^{256}\equiv1\pmod{1024}\). Denote the prescribed set by \(S_\ell\).

To justify \eqref{eq:exps}, consider a contributing word with its true values of \(V_j\). The test at time one gives \(V_0\ge 5\). At subsequent times the residues are units modulo \(9\), so \(V_j\ge5\). Hence
\[
  5\le V_\ell\le13(18/5)^s2^{-\ell}.
\]
If \(s\le\ell/2\), the right hand side is at most \(13(9/10)^{30}<5\). In the other direction the first bit gives \(2^\ell V_\ell\ge6\cdot3^s\). If \(3s>2(\ell+12)\), then \(3^2>2^3\) implies \(V_\ell>2^{14}\). All terminal residues are then accepted. In this case the terminal sum is independent of the exponent, and a representative in \eqref{eq:exps} suffices.

Define the integer upper bound
\begin{equation}\label{eq:terminal}
 C_{\ell,e}(r,v)=\max_{\substack{a\bmod Y,\ h\bmod9\\s\in S_\ell}}
 \ \sum_{\substack{k\in K_{m,e}(h)\\ (a+3^s k)\bmod Y\in E(r,v)}}
             \ce{W/k}.
\end{equation}
The maximum is taken once for the entire sum. Allowing parameter choices that do not come from a word can only increase this bound.

\subsection{Fourier analysis of the terminal maximum}

For \(\ell\ge140\) one can quantify the loss in replacing the maximum in \eqref{eq:terminal} by an average. Fix \(h\), put \(f=\ind_{E(r,v)}\), and on \(\Z/Y\Z\) set
\[
 w(j)=\sum_{\substack{k\in K_{m,e}(h)\\k\equiv j\bmod Y}}\ce{W/k},
 \qquad L_s(a)=\sum_j w(j)f(a+3^s j).
\]
Use \(\widehat f(t)=Y^{-1}\sum_j f(j)e^{-2\pi i tj/Y}\), and likewise for \(w\).
For \(1\le b\le10\) write \(\Lambda_b\) for the frequencies of additive order \(2^b\) and \(Q_b(f)=\sum_{t\in\Lambda_b}|\widehat f(t)|^2\).
The mean of \(L_s(a)\) over \(a\) is \(\mu=Y\widehat w(0)\widehat f(0)\) for every \(s\). For independent uniform \(a\bmod Y\) and \(s\bmod256\), we have
\begin{equation}\label{eq:fourier}
 \mathop{\rm Var}(L_s(a))=Y^2\sum_{b=1}^{10}
      \frac{Q_b(f)Q_b(w)}{2^{b-1}} .
\end{equation}
Indeed, the Fourier coefficient in \(a\) at \(t\) is \(Y\widehat f(t)\widehat w(-3^s t)\). For \(b\ge3\), the powers of \(3\) modulo \(2^b\) have order \(2^{b-2}\), by successive squaring starting from \(3^2-1=8\). They omit \(-1\) modulo \(8\), so adjoining signs gives all odd units. The cases \(b=1,2\) are immediate. Since \(w\) is real, averaging \(|\widehat w(-3^s t)|^2\) over \(s\) therefore gives the mean over \(\Lambda_b\) whenever \(t\in\Lambda_b\). Parseval's identity yields \eqref{eq:fourier}.

Since \(0\le L_s(a)\le C_{\ell,e}(r,v)\), we obtain for \(\mu>0\)
\[
 C_{\ell,e}(r,v)\ge\mu+\frac{Y^2}{\mu}
     \sum_{b=1}^{10}\frac{Q_b(f)Q_b(w)}{2^{b-1}}.
\]
Thus even one common frequency order with positive energy forces a strict gap above the mean. In the finite estimate below we keep the full maximum.

\subsection{Inverse paths for the first three ranges}
Additional restrictions come from the inverse branches of \(T\). Let \(J_0(0)=1\) and for \(1\le d\le6\) define a function on residues modulo \(3^d\) by
\begin{equation}\label{eq:inverse}
 J_d(r)=\min\left(\{3^d\}\cup
  \left\{2^e J_{d-1}\left(\frac{2^er-1}{3}\bmod 3^{d-1}\right)
       : 1\le e\le9,\quad  2^er\equiv1\pmod3\right\}\right).
\end{equation}
Every \(x\in\X\) satisfies \(xJ_d(x\bmod3^d)\ge3^dF\). This follows by induction. The first option uses \(x\ge F\). For each other option the odd integer \(y=(2^ex-1)/3\) has \(T^ey=x\), hence belongs to \(\X\). Now \(2^ex=3y+1\) and the induction hypothesis for \(y\) gives the required bound. Restricting the exponents in \eqref{eq:inverse} to \(e\le9\) merely omits possible tests.

For \(\ell=61,62,63\), the inequality \(x<2^\ell(k+1)\) gives a second upper bound on the terminal weight. Write \(R_0=\{2,8\}\), \(R_1=\{2\}\). For each \(c\bmod729\) put \(r_k=(c+2^\ell k)\bmod729\) and form
\[
 B_{\ell,e}=\max_{c\bmod729}
 \sum_{\substack{1152\le k<2304,\ r_k\bmod9\in R_e\\
               (k+1)J_6(r_k)>729\cdot2^{71-\ell}}}\ce{W/k}.
\]
The actual choice \(c=x_*\bmod729\) is among those tested. We have enlarged the range of \(k\) in the first shell and dropped the ten terminal tests in this second estimate. The exact maxima are
\begin{center}
\begin{tabular}{crr}
\toprule
\(\ell\)&\(B_{\ell,0}\)&\(B_{\ell,1}\)\\
\midrule
61 & 39\,731\,102\,200 & 39\,731\,102\,200\\
62 & 141\,639\,016\,643 & 81\,791\,904\,892\\
63 & 166\,212\,271\,693 & 84\,919\,451\,483\\
\bottomrule
\end{tabular}
\end{center}
Set \(C'_{\ell,e}=\min(C_{\ell,e},B_{\ell,e})\) for these three lengths, and \(C'_{\ell,e}=C_{\ell,e}\) for all others.

\subsection{Evaluation and normalization}
The prefix mass includes the Jacobian and \(2^{-\ell}\) in \eqref{eq:k}. Its unit is \(1/(3Z)\). The weights \(C'_{\ell,e}\) include the remaining reciprocal \(1/k\) in units of \(1/W\). Including the factor \(1/3\) in the proposition therefore gives the upper bound
\begin{equation}\label{eq:total}
 \frac{S_0+S_1}{9ZW},\qquad
 S_e=\sum_{\ell=61}^{613}\ \sum_{r,v}
                      P_{\ell,e}(r,v) C'_{\ell,e}(r,v).
\end{equation}
For a fixed integration variable, word and representative, the conditions entering the two bounds for \(C'\) are both necessary. Thus taking their minimum is valid before summing over cells. Each initial integer belongs to one shell and, up to endpoints of measure zero, each value of \(V_1\) belongs to one part.

The integer recurrence gives
\begin{center}
\begin{tabular}{cr}
\toprule
Part \(e\)& \(S_e\)\\
\midrule
0 & \(1\,902\,864\,105\,078\,292\,341\,610\,733\,949\)\\
1 & \(1\,107\,696\,283\,034\,799\,107\,296\,212\,037\)\\
\bottomrule
\end{tabular}
\end{center}
Their sum is \(3\,010\,560\,388\,113\,091\,448\,906\,945\,986\).
Multiplying this integer by \(10^7\) gives less than \(168886\cdot9\cdot 2^{94}\). This proves Proposition~\ref{prop:finite}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The finite estimate applies to \(A\) by nonnegativity. The remaining integers are at least \(9\cdot2^{621}>2^{624}\). Lemmas~\ref{lem:telescope} and \ref{lem:tail} give
\[
 \frac{R(A)}3
 <0.0168886+2\cdot10^{-7}+\left(\frac{13}3+\frac1{30}\right)\frac dF.
\]
The inequality \(\log(1+u)\le u\) gives \eqref{eq:main}. Finally,
\[
 0.016889+\frac{131}{30\cdot2^{18}}
 <\frac{2}{41}\sum_{j=0}^{4}\frac{1}{(2j+1)3^{2j+1}}
 <\frac{\log2}{41},
\]
by the series for \(2\operatorname{arctanh}(1/3)\).
\end{proof}

\section{Consecutive starts and forced valuations}\label{sec:pairs}

The equation \(T(n+1)=1+g(T(n))\) cannot hold for a single function \(g\). Indeed, \(T(3)=T(10)=5\), whereas \(T(4)=2\) and \(T(11)=17\). A comparison of the two orbits retains the information lost at the first step.

Write \(\C(x)\) for the assertion that \(x\) reaches \(1\). For each integer \(t\ge0\) let
\[
 w=4t+3,\qquad v=v_3(w),\qquad s=v+2,\qquad
 n(t)=2^s\frac{w}{3^v}-1 .
\]
For an odd integer \(u\) and \(0\le i\le s\), direct induction gives
\begin{equation}\label{eq:run}
        T^i(2^s u-1)=3^i2^{s-i}u-1 .
\end{equation}
Using this identity also for the first iterate of \(n(t)-1\) yields
\begin{equation}\label{eq:pair}
 \big(T^{s+2}(n(t)-1),T^{s+2}(n(t))\big)=(3t+2,27t+20).
\end{equation}
For example \(t=1\) gives the pair \(26,27\), which reaches \(5,47\) after four shortcuts.

\begin{prop}\label{prop:successor}
If a least counterexample \(n\) exists, then \(n=n(t)\) for a unique \(t\), and \(\C(3t+2)\) holds while \(\C(27t+20)\) fails. Writing \(r=v_2(n+1)-1\), the valuations of \(n\) begin with \(1^r,2\), where \(1^r\) denotes \(r\) consecutive ones. They cannot begin with \(1^r,2,1,6\).
\end{prop}
\begin{proof}
The least counterexample must be \(3\bmod4\), since even integers and integers \(4a+1>1\) descend in at most two shortcuts. Also \(n\not\equiv2\bmod3\), since otherwise \((2n-1)/3\) would be a smaller predecessor. Write \(n=2^su-1\) with \(s\ge2\), \(u\) odd and \(3\nmid u\). At time \(s+1\) the pair starting at \(n-1,n\) is \((b,3b+1)\), where \(b=(3^{s-1}u-1)/2\). Odd \(b\) forces equality at the next step. Hence \(b\) is even and \(3^{s-2}u\equiv3\bmod4\), yielding the prescribed \(t\). Conversely \(v_2(n+1)=s\) recovers the exponent and hence \(t\). Equation~\eqref{eq:pair} gives the claimed failure of the implication.

Put \(r=s-1\). By \eqref{eq:run} the first \(r\) valuations are \(1\) and \(x_r=2\cdot3^ru-1=8y+1\) for some \(y\), since \(b\) is even. Thus \(a_r=2\) and \(x_{r+1}=6y+1\). With \(z=(n-1)/2\), the identity \eqref{eq:run} gives \(T^rz=4y\) and hence \(\C(y)\).

If the next two valuations are \(1,6\), then \(y\) is odd, \(x_{r+2}=9y+2\) and \(v_2(27y+7)=6\), or \(y\equiv59\pmod{128}\). Substitution gives the first three valuations \(1,2,1\) for \(y\), and
\[
       U^3(y)=\frac{27y+23}{16}=4x_{r+3}+1 .
\]
As \(U(4u'+1)=U(u')\) for odd \(u'\), the two trajectories meet, contradicting the choice of \(n\).
\end{proof}
In particular, the conjecture is equivalent to the implication
\(\C(3t+2)\Rightarrow\C(27t+20)\) for every \(t\ge0\). The next result quantifies a limitation of testing that implication by following the two original starts for a finite time.

\section{A lower bound for simultaneous survival}\label{sec:survival}

Let \(I\) be any interval of \(M\) consecutive nonnegative integers and define
\[
 K=\ce{\log_2 M},\qquad D=K+\f{K/5},\qquad
 H_2(p)=-p\log_2p-(1-p)\log_2(1-p).
\]
Let \(R(I)\) count the indices \(t\in I\) for which \(n=n(t)\) satisfies
\begin{align}
 \max_{0\le i\le D}T^i(n-1)&< n\le \min_{0\le i\le D}T^i n,\label{eq:separate}\\
 A_q(n)&<\rho q\qquad(1\le q\le\f{D/\rho}).\label{eq:nocross}
\end{align}
Here \(A_q(n)\) denotes the valuation sum starting at \(n\). Condition \eqref{eq:separate} rules out a meeting even at different times in the two segments.

\begin{thm}\label{thm:many}
Uniformly over \(I\), as \(M\to\infty\),
\begin{equation}\label{eq:lower}
 R(I)\gg \frac{M^\beta}{\sqrt{\log M}},\qquad
 \beta=\frac45H_2\left(\frac{6/\rho-1}{4}\right)=0.70852\ldots .
\end{equation}
This result is independent of \eqref{eq:floor}.
\end{thm}

\begin{lem}\label{lem:rot}
Among the binary words of length \(m\) with \(j\) ones, where \(\rho j>m\), at least the fraction
\[
                    \frac{\rho j-m}{(\rho-1)m}
\]
have \(\rho s_i>i\) at every \(1\le i\le m\), with \(s_i\) the number of ones in the first \(i\) positions.
\end{lem}
\begin{proof}
For a fixed word put \(S_i=\rho s_i-i\), \(S_0=0\), \(b=\min_{0\le i\le m} S_i\) and \(R=S_m>0\). For \(b\le u<b+R\), take the last index \(r\) with \(S_r\le u\). Since \(S_m\ge b+R\), we have \(r<m\). The rotation starting just after \(r\) has positive partial sums. Before wrapping around, this follows from the last choice of \(r\). After wrapping around, each partial sum is at least \(R+b-S_r>0\). Each index \(r\) accounts for a set of \(u\) of length at most \(\rho-1\), since \(S_r\le u<S_{r+1}\). Thus at least \(R/(\rho-1)\) of the \(m\) marked rotations work. Averaging over all words proves the result, including words of smaller period.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:many}]
Set
\[
 k=\f{\log_2(M/8)},\quad r=D-k,\quad h=r+20,\quad
 m=k-h,\quad j=\ce{D/\rho}-h .
\]
All parameters below are used for sufficiently large \(M\). We have \(D=6k/5+O(1)\), \(h=k/5+O(1)\), and
\[
 m=4k/5+O(1),\qquad j/m=p+O(1/k),\qquad
 p=(6/\rho-1)/4\in(2/3,7/10).
\]
In the last half of \(I\) impose \(t\equiv1\pmod3\) and \(9t+7=2^h a\) for integral \(a\). This is one class modulo \(3\cdot2^h\), so at least \(2^m\) consecutive terms of that progression are available, since \(3\cdot2^k\le3M/8\). Choose exactly \(2^m\) such terms. The corresponding \(a\)'s form a progression of difference \(27\), and \(a\ge2^m\) because \(t\ge\f{M/2}\).

We have \(v_3(4t+3)=0\), so \(n=16t+11\). At time four the two orbits are at
\[
 y=3t+2=(2^h a-1)/3,\qquad z=27t+20=3\cdot2^h a-1 .
\]
The first four parities of \(n\) are \(1101\). Those of \(z\) begin with \(h\) ones. On the other side \(T(y)=2^{h-1}a\), so
\[
                  T^h(y)=a,\qquad T^h(z)=3^{h+1}a-1.
\]
For uniform choice among the selected indices, the next \(m\) parities from each of these two values are separately uniform binary words, by \eqref{eq:shift} and the odd common differences. They may be dependent. We bound the number rejected by each condition separately.

\medskip\noindent\emph{The upper start.}
For the word from \(3^{h+1}a-1\), prescribe \(j\) ones and the strict prefix inequalities of Lemma~\ref{lem:rot}. This retains at least
\[
 c_m\binom mj,\qquad c_m=\frac{\rho j-m}{(\rho-1)m}
          \longrightarrow\frac{2-\rho}{4(\rho-1)}>1/10
\]
choices. On the orbit from \(z\), all prefixes up to time \(k\) have \(\rho s_i>i\). Even if every remaining bit is zero, \(\rho(h+j)>D\), since \(\rho\) is irrational. Thus the inequalities hold through time \(D\). They also hold for the four initial bits from \(n\), so \(\rho s_i(n)>i\) for \(1\le i\le D\). It follows that \(T^in\ge3^{s_i(n)}2^{-i}n>n\). Since \(s_D(n)>\f{D/\rho}\), the \((q+1)\)-st odd input occurs before time \(D\) for each \(q\) in \eqref{eq:nocross}. Its time \(A_q(n)\) satisfies \(s_{A_q(n)}(n)=q\), proving \eqref{eq:nocross}.

\medskip\noindent\emph{The lower start.}
From \(n-1\) the first four values after the start are \(8t+5,12t+8,6t+4,y\), all below \(n\). The segment from \(y\) to \(a\) is also below \(n\). It remains to control the first \(m+r\) iterates of \(a\), a slightly longer segment than necessary. Put
\[
   P_i=s_i(a),\qquad W_i=3^{P_i}2^{-i}\qquad(0\le i\le m).
\]
Under the uniform word law, \(W_i\) is a nonnegative martingale of mean one. By the maximal inequality, at most \(4\cdot 2^{m-h}\) choices have \(\max_{i\le m} W_i>2^h/4\). For every other choice, the affine iterate formula gives
\begin{equation}\label{eq:aff}
 T^i a=W_i\left(a+\sum_{b<i}\eta(T^ba)\,2^b3^{-P_{b+1}}\right)
 \le W_i(a+2^i)\le 2^{h-1}a<n .
\end{equation}

Additionally discard the choices with \(P_m\ge j+18\). As \(j/m>2/3\), successive binomial coefficients beyond \(j\) have ratio at most \(1/2\). Thus this step removes at most \(2^{-17}\binom mj\) choices. For the remaining words,
\[
 \rho P_m-m+(\rho-1)r
 \le \rho(j+17)-m+(\rho-1)r < h-2\rho .
\]
Indeed \(j<D/\rho+1-h\) and \(h=r+20\). Since \(T(X)+1\le(3/2)(X+1)\) and \(a\ge 2^m\), equation~\eqref{eq:aff} yields, for \(0\le b\le r\),
\[
 T^{m+b}a+1\le (3/2)^r(2W_m a+1)
 \le 3(3/2)^r W_m a\le 2^h a/3<n .
\]
This proves the other half of \eqref{eq:separate}.

Finally, Stirling's formula gives
\[
 \binom mj\asymp 2^{mH_2(p)}/\sqrt m
       \asymp M^\beta/\sqrt{\log M}.
\]
The maximal-inequality loss is \(O(M^{3/5})\), which is smaller in order since \(p<7/10\) and \(H_2(7/10)>7/8\). Subtracting the two losses from the upper-start count proves \eqref{eq:lower}.
\end{proof}

\subsection*{Comparison with an upper bound}
For context, the estimate in Avitia \cite[Theorem 5.2, (38a)]{Avitia} implies
\begin{equation}\label{eq:comparison}
                     R(I)\ll M^{0.940068}.
\end{equation}
We give the deduction to specify the time scale. For an interval of \(B\) positive starts put \(b=\ce{\log_2 B}\), \(l=\f{b/5}\) and \(u=b-3l\). At time \(b+l\), a start \(x\) with \(T^{b+l}x\ge x/2\) must have \(\rho s_{b+l}(x)-(b+l)\ge-2\), apart from \(O((3/2)^{b+l})\) small starts. Indeed \(T^i x\le3^{s_i(x)}2^{-i}x+(3/2)^i\), by induction. For large \(b\) the hypotheses \(3l\le b\le11l\) and \(u\ge l/21\) hold. The second estimate of (38a) gives
\[
 \ll 2^{0.950004u+3(0.933444)l}\ll B^{0.940068}
\]
such starts, which absorbs the small ones.

To transfer this estimate to \(t\), fix \(v=v_3(4t+3)\). The formula for \(n(t)\) places the corresponding starts in an interval of length at most \(1+16M(2/3)^v\). The indices with \(v\ge\ce{\log_3 M}\) contribute at most one by congruence. For each smaller \(v\), partition that interval into at most \(17\) intervals of lengths at most \(M\) and at most \(17M(2/3)^v\). Their deadlines do not exceed \(D\). Apply the preceding estimate to each interval and sum the geometric series over \(v\). This proves \eqref{eq:comparison} using the cited preprint. Neither Theorem~\ref{thm:main} nor Theorem~\ref{thm:many} depends on it.

The lower bound concerns finite segments. In particular, the starts constructed in Theorem~\ref{thm:many} may reach \(1\) later. To prove convergence by Corollary~\ref{cor:cross}, one still needs a crossing for every odd start, with the distinctness condition in force.

\appendix
\section{Reproducing the finite calculation}\label{sec:repro}
Appendix~\ref{sec:listing} gives the C++ program for the finite recurrence. The source archive also contains \texttt{anc/checks.py} and the reference output \texttt{anc/certificate.log}. With a compiler supporting signed 128-bit integers, run the following commands from the directory containing \texttt{main.tex}.
\begin{verbatim}
sed '1d;$d' certificate.tex > certificate.cpp
g++ -std=c++17 -O3 -march=native -fopenmp-simd \
    certificate.cpp -o certificate
./certificate > reproduced.log
cmp anc/certificate.log reproduced.log
python3 anc/checks.py reproduced.log
\end{verbatim}
The last command also checks the example \(m=27\) and the two collision identities in Proposition~\ref{prop:successor} below \(2^{20}\). These tests are separate from the proof of those identities. The code does not repeat the external verification \eqref{eq:floor}.

For clarity, the following details explain the integer implementation of \eqref{eq:terminal}. For fixed \(r\) and each \(y\bmod Y\), membership in \(E(r,v)\) is increasing in \(v\). Binary search gives its first admissible index. Sort the \(Y\) pairs consisting of that index and \(y\). For fixed \(h,s,m,e\), assemble the array
\[
 B(j)=\sum_{\substack{k\in K_{m,e}(h)\\ 3^s k\equiv j\bmod Y}}\ce{W/k}.
\]
Maintain a sum for each translation \(a\bmod Y\). When \(y\) enters the set, add \(B(y-a)\) to that sum. The maximum after all entries at a given index equals the translated maximum at that index. Intermediate maxima are harmless since all weights are nonnegative. Take maxima over the allowed \(h,s\), then propagate them upwards along the grid. All groups of prefix lengths share this ordering. The calculation of \eqref{eq:inverse} is independent of this optimization.

Grid values are stored in units of \(1/N\), with \(2^{58}\) representing infinity. Even its halved value exceeds the largest finite grid entry. The largest temporary in a grid update is below \(2^{60}\). For the ten terminal steps one starts at most at \(2^{14}NY\), so the intermediate integers are below \(2^{45}\). There are at most \(6(39N+1)\) active cells. Splitting a mass with upward rounding adds at most one unit per cell per step, and
\[
 (13/2)Z+3Z\,2^{-40}+612\cdot6(39N+1)<7Z.
\]
At most \(256\) candidate integers \(k\) occur in the two classes, so each terminal sum is at most \(256\ce{W/1152}<W\). Thus masses and terminal sums fit signed 64-bit integers. Each \(S_e\) is bounded by \(553\cdot7ZW\), within the signed 128-bit range. The final comparison is made only after checking both integer totals against their displayed values.

\section*{Author's contribution and use of generative AI}
Idriss Olivier Bado initiated this study by asking how the orbit of \(n\) constrains that of \(n+1\). He proposed using the sum of \(2\)-adic valuations along the odd orbit to study descent. His initial analysis yielded the crossing criterion with margin \(1/40\) and the two restrictions on the initial valuations of a least counterexample stated in Proposition~\ref{prop:successor}.

The author used ChatGPT (OpenAI) to search the literature, develop and check mathematical arguments, refine the bound leading to the \(1/41\) criterion, write and test the verification code, and prepare the manuscript in English.

\clearpage
\section{Integer certificate in C++17}\label{sec:listing}
\noindent The listing below is the complete program used in Appendix~\ref{sec:repro}. The file
\texttt{certificate.tex} contains this program between the opening and closing lines of a
\texttt{verbatim} environment.
\begingroup
\fontsize{8.7}{11.3}\selectfont
\input{certificate.tex}
\endgroup
\end{document}

%% file: certificate.tex
\begin{verbatim}
// Logarithmic corrections and valuation thresholds in the 3n+1 problem.
// Idriss Olivier Bado. Integer certificate. GCC or Clang with signed 128-bit integers.
// g++ -O3 -std=c++17 -march=native -fopenmp-simd certificate.cpp -o certificate
#include <algorithm>
#include <array>
#include <cstdint>
#include <iostream>
#include <stdexcept>
#include <string>
#include <utility>
#include <vector>

namespace {
using I = std::int64_t;
using Big = __int128_t;
using namespace std;
constexpr I N=8192, Z=I(1)<<54, W=I(1)<<40;
constexpr int Y=1024, groups=7, last=613;
constexpr int units[]={1,2,4,5,7,8};
constexpr int first[]={61,66,74,84,96,113,140};
constexpr int endAt[]={65,73,83,95,112,139,613};
constexpr I b[9]={0,62805,13*N,0,62805,46421,0,62805,10*N};
using Row=array<I,9>;
using Terminal=array<array<array<I,2>,groups>,9>;
void check(bool yes) { if(!yes) throw runtime_error("Certificate check failed"); }
string decimal(Big x) {
    if(x<10) return string(1,char('0'+int(x)));
    return decimal(x/10)+char('0'+int(x%10));
}
int nextResidue(int r,int bit) { return 5*(bit?3*r+1:r)%9; }
I advanceV(I v,int bit,I scale) {
    check(v%2==0);
    return bit?3*(v+scale)/2:v/2;
}
// The finite grid is scaled by N. The last index is absorbing.
vector<I> makeGrid() {
    vector<I> grid;
    for(int j=2;j<=40;++j)
        for(I t=N;t<2*N;++t) grid.push_back(t<<j);
    grid.push_back(I(1)<<58);
    return grid;
}
// The residue y modulo 1024 determines the final ten bits.
// Use denominator N*Y with no rounding in these ten steps.
bool survives(int r,int y,I gridV) {
    I v=min(gridV,16384*N)*Y;
    for(int j=0;j<10;++j){
        int bit=y&1;
        v=advanceV(v,bit,N*Y);
        r=nextResidue(r,bit);
        y=bit?(3*y+1)/2:y/2;
        if(v<b[r]*Y)return false;
    }
    return true;
}
vector<pair<int,int>> orderedThresholds(const vector<I>& grid,int r) {
    vector<pair<int,int>> order;
    for(int y=0;y<Y;++y){
        int low=-1,high=int(grid.size())-1;
        while(high-low>1) {
            int mid=(low+high)/2;
            if(survives(r,y,grid[mid]))high=mid;
            else low=mid;
        }
        check(survives(r,y,grid[high]));
        if(high>0)check(!survives(r,y,grid[high-1]));
        order.emplace_back(high,y);
    }
    sort(order.begin(),order.end());
    return order;
}
// Every y enters once. Accumulate the weights at y-a for all
// translations a=-1-u. Propagate the maxima up the grid.
void terminalForResidue(const vector<I>& grid,int r,bool extra,
                        vector<Terminal>& table) {
    auto order=orderedThresholds(grid,r);
    for(int upper=0;upper<2;++upper) {
        // upper = 0 for the first shell, m = 68.
        for(int h=0;h<9;++h) {
            int g=1;
            for(int s=0;s<256;++s,g=3*g%Y) {
                array<I,2*Y> weight{};
                array<I,Y> sums{};
                for(int k=(upper?9:12)*128;k<18*128;++k) {
                    int a=(k+9-h)%9;
                    if(a==0||(!extra&&upper&&a==3))
                        weight[k*g%Y]+=(W+k-1)/k;
                }
                copy_n(weight.begin(),Y,weight.begin()+Y);
                I best=0;
                for(auto [idx,y]:order) {
                    const I *z=weight.data()+y+1;
                    #pragma omp simd reduction(max:best)
                    for(int u=0;u<Y;++u) {
                        sums[u]+=z[u];
                        best=std::max(best,sums[u]);
                    }
                    for(int c=0;c<groups;++c) {
                        if(c!=groups-1&&(s<first[c]/2||3*s>2*(endAt[c]+12)))continue;
                        I &cell=table[idx][r][c][upper];
                        cell=max(cell,best);
                    }
                }
                check(best<W);
            }
            check(g==1);
        }
        for(size_t i=1;i<grid.size();++i)
            for(int c=0;c<groups;++c) {
                I &cell=table[i][r][c][upper];
                cell=max(cell,table[i-1][r][c][upper]);
            }
    }
}
// Inverse restrictions on the first three shells.
using Caps = array<array<I,2>,3>;
Caps inverseCaps(){
 Caps caps{};
 vector<int> J(1,1);
 int d3=1;
 for (int d=1;d<=6;++d) {
  d3*=3;
  vector<int> next(d3,d3);
  for(int r=0;r<d3;r++)for(int e=1;e<=9;e++) {
   int w=((r<<e)+d3-1)%d3;
   if(w%3==0)next[r]=min(next[r],(J[w/3]<<e));
  }
  J.swap(next);
 }
 int b=1;
 for(int ell=0;ell<64;ell++,b=(2*b)%d3)if(ell>=61){
  for(int extra=0;extra<2;extra++){
   int64_t best=0;
   for(int a=0;a<d3;a++){
    int64_t value=0;
    for(int k=1152;k<2304;k++){
     int r=(a+b*k)%d3;
     if((r%9==2||(!extra&&r%9==8)) && (k+1)*J[r]>(d3<<(71-ell)))value+=(W+k-1)/k;
    }
    best=max(best,value);
   }
   caps[ell-61][extra]=best;
   cout<<"cap "<<ell<<" "<<extra<<" "<<best<<"\n";
  }
 }
 return caps;
}

// Mass units are 1/(3 Z). All rounding is upwards.
Big certificate(const vector<I>& grid,const Caps& caps,bool extra) {
    const int M=int(grid.size())-1;
    vector<Terminal> pay(M+1);
    for(int r:units) terminalForResidue(grid,r,extra,pay);
    vector<Row> p(M+1),q(M+1);
    vector<array<int,2>> next(M+1);
    const I lo=extra?33*N/2:10*N, hi=extra?21*N:33*N/2;
    for(int i=0;i<=M;++i){
        for(int bit=0;bit<2;++bit) {
            I v=advanceV(grid[i],bit,N);
            next[i][bit]=min(M,int(lower_bound(grid.begin(),grid.end(),v)-grid.begin()));
            if(i==M)check(next[i][bit]==M);
        }
        if(!extra&&grid[i]==10*N)p[i][8]=3*(Z>>40);
        if(i>0) p[i][8]+=max<I>(0,min(grid[i],hi)-max(grid[i-1],lo))*(Z/N);
    }
    Big total=0;
    for(int ell=1;ell<=last;++ell) {
        I mass=0;
        int c=0;
        while(ell>endAt[c])++c;
        for(int i=0;i<=M;++i)for(int r:units){
            mass+=p[i][r];
            if(ell>=61) {
                I weight=pay[i][r][c][ell>61];
                if(ell<=63) weight=min(weight,caps[ell-61][extra]);
                total+=Big(p[i][r])*weight;
            }
        }
        check(mass<7*Z);
        if(ell==61)cout<<"m=68   "<<decimal(total)<<"\n";
        if(ell==last)break;
        fill(q.begin(),q.end(),Row{});
        for(int i=0;i<=M;++i)for(int r:units)if(p[i][r]){
            for(int bit=0;bit<2;++bit){
                int t=nextResidue(r,bit);
                if(advanceV(grid[i],bit,N)>=b[t])
                    q[next[i][bit]][t]+=(p[i][r]+1)/2;
            }
        }
        p.swap(q);
    }
    cout<<"m=68..620   "<<decimal(total)<<"\n";
    return total;
}
} // namespace
int main(){
    for(int r=0;r<9;++r){
        check(b[r]<=2*b[nextResidue(r,0)]);
        if(r!=2&&r!=8)check(3*(N+b[r])<2*b[nextResidue(r,1)]);
        else check(nextResidue(r,1)==8);
    }
    const auto grid=makeGrid();
    const auto caps=inverseCaps();
    Big a=certificate(grid,caps,false);
    Big d=certificate(grid,caps,true);
    cout<<"numerator "<<decimal(a+d)<<endl;
    check(decimal(a)=="1902864105078292341610733949");
    check(decimal(d)=="1107696283034799107296212037");
    check((a+d)*10000000 < Big(168886)*9*Z*W);
    cout<<"Finite estimate verified."<<endl;
}
\end{verbatim}

%% file: main.bbl
{\small
\begin{thebibliography}{9}
\bibitem{Avitia}
J. Avitia, \emph{Effective abc and four-piece separation for Collatz trajectories}, \rs{448}, version 1, 25 December 2026.

\bibitem{Barina}
D. Ba\v rina, \emph{Improved verification limit for the convergence of the Collatz conjecture}, The Journal of Supercomputing \textbf{81} (2025), article 810.
\href{https://doi.org/10.1007/s11227-025-07337-0}{doi:10.1007/s11227-025-07337-0}.

\bibitem{Faulconer}
M. Faulconer, \emph{A bound on the total logarithmic gap of positive Collatz cycles}, \rs{217}, version 1, 24 November 2026.

\bibitem{Lean}
\texttt{lean\_assurance\_lab}, \emph{Sharp total gap bounds for rational Collatz cycles of a fixed denominator}, \rs{430}, version 1, 22 December 2026.

\bibitem{NFB}
B. Nikzad, K. Frinkle and F. Bagherzadeh, \emph{On bounds for reciprocal sums and residues in Collatz orbits, and their consequences}, \href{https://hexagonmath.org/pdf/2611.00033v1}{Hexagon 2611.00033, version 1}, revised 26 October 2026.
\end{thebibliography}}
